\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Wermer's theorem on invariant subspaces is sharp},pdfauthor={Tejasvi Singh Tomar}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\sg}{\mathsf{g}}
\newcommand{\ip}[2]{\langle #1, #2\rangle}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{Wermer's theorem on invariant subspaces is sharp}
\author{Tejasvi Singh Tomar}
\date{}
\begin{document}
\begin{abstract}
Let $U$ be an invertible operator on a Banach space whose spectrum has more than one point. By a theorem of Wermer from 1952, $U$ has a nontrivial closed invariant subspace if $\sum_{n\in\Z}\log\|U^n\|/(1+n^2)<\infty$. Lyubich and Macaev showed in 1962 that a condition of this kind is sharp for the separation of the spectrum by means of invariant subspaces. We show that it is sharp also for the mere existence of invariant subspaces, already on Hilbert space. Let $\theta:[0,\infty)\to[0,\infty)$ be continuous and concave with $\theta(0)=0$ and $\theta(s)/s\to0$ as $s\to\infty$, let $\theta(e^t)$ be a convex function of $t$, and suppose that $\sum_{n\ge1}\theta(n)/n^2=\infty$; an example is $\theta(s)=s/\log s$ for large $s$. Then there is an operator $T$ on $\ell^2$ with spectrum $[-1,1]$ and $\|e^{isT}\|\le e^{\theta(|s|)}$ for all real $s$ such that none of the operators $e^{isT}$, $s\ne0$, has a nontrivial closed invariant subspace. The operator $T$ is constructed as a strong limit of nilpotent operators of finite rank that satisfy the same estimate. The main step is that the norms of $d/dx$ on the spaces of polynomials of degree less than $n$, with a weighted $L^2$-norm, are unbounded if the logarithmic integral of the weight diverges. This gives nilpotent operators that are close to self-adjoint operators of norm one and generate groups of slow growth.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Subspaces are closed, and operators are linear and, unless stated otherwise, bounded; all spaces are complex. An operator is \emph{transitive} if it has no invariant subspaces except $\{0\}$ and the whole space. Transitive operators on Banach spaces were constructed by Enflo \cite{Enf87} and Read \cite{Rea84}, and recently on $\ell^2$ \cite{A5}. On the other hand, many conditions are known under which an operator has a nontrivial invariant subspace. One of the oldest is due to Wermer. It restricts the growth of the powers of an invertible operator in both directions.

\begin{theorem}[Wermer]\label{thm:wermer}
Let $U$ be an invertible operator on a Banach space whose spectrum has more than one point. If the series
\begin{equation}\label{eq:wermer}
\sum_{n\in\Z}\frac{\log\|U^n\|}{1+n^2}
\end{equation}
converges absolutely, then $U$ is not transitive.
\end{theorem}

Wermer \cite{Wer52} proved this under slightly stronger assumptions on the numbers $\|U^n\|$. The general case is due to Colojoar\u{a} and Foia\c{s} \cite[p.~154]{CF68} and to Atzmon \cite[Section~6]{Atz80}; see \cite[Theorem~1.3]{Atz84} and the remarks there, also for hyperinvariant subspaces. If~\eqref{eq:wermer} converges absolutely, then the spectrum lies on the unit circle $\T$. By results of Beurling and Domar \cite{Dom56} the algebra of all functions $f(\lambda)=\sum_nc_n\lambda^n$ on $\T$ with $\sum_n|c_n|\|U^n\|<\infty$ contains in this case nonzero functions with arbitrarily small supports. With the operators $f(U)$ one finds invariant subspaces that belong to parts of the spectrum. Lyubich and Macaev \cite{LM62} obtained corresponding results for operators $T$ with real spectrum, under conditions on the norms of the operators $e^{isT}$, $s\in\R$, or on the growth of the resolvent near the real axis.

Are these conditions necessary? For the separation of the spectrum this question was answered in \cite{LM62}. The first example there is the multiplication by the variable on a Hilbert space that consists of functions of a quasianalytic class on $[0,1]$: this operator and its restrictions to all nonzero invariant subspaces have the spectrum $[0,1]$. Furthermore, let $\alpha:\R\to[1,\infty)$ be measurable and locally bounded with $\alpha(s+t)\le\alpha(s)\alpha(t)$ for $s,t\in\R$ and $\int_\R\log\alpha(t)(1+t^2)^{-1}dt=\infty$. By \cite[Theorem~2]{LM62} and its proof (an error is corrected in \cite{LM66}) there is an unbounded operator $A$ with real spectrum on a Hilbert space such that $iA$ generates a group of operators $U_t$ with $\|U_t\|\le\alpha(t)$, but $A$ has no nonzero invariant subspace on which it is everywhere defined and bounded. So the spectrum of $A$ cannot be separated. Atzmon and Sodin \cite{AS99} found compact perturbations of self-adjoint operators and of the bilateral shift whose spectrum is inseparable in the strong sense of the first example, and the same holds for the adjoint operators.

However, these examples do not show that the conditions are needed for the existence of invariant subspaces. For instance, in the first example the functions that vanish at a given point form a nontrivial invariant subspace. The same can be seen in the setting of Theorem~\ref{thm:wermer}. Let $\theta$ be as in Theorem~\ref{thm:main} below, and let $U$ be the bilateral shift on the space of all sequences $(c_n)_{n\in\Z}$ with $\sum_n|c_n|^2e^{2\theta(|n|)}<\infty$. Then $\|U^n\|\le e^{\theta(|n|)}$. By the theorem of Denjoy and Carleman, see \cite[Chapter~IV]{Koo88}, the functions $\sum_nc_n\lambda^n$ form a quasianalytic class, and hence the spectrum of the restriction of $U$ to every nonzero invariant subspace contains $\T$. But the sequences with $\sum_nc_n=0$ form an invariant subspace of codimension one. We show that Wermer's condition is sharp also for the existence of invariant subspaces, for bounds of regular growth that are the same in both directions.

\begin{definition}
A \emph{regular growth function} is a continuous nondecreasing function $\theta:[0,\infty)\to[0,\infty)$ with $\theta(0)=0$ such that $\theta$ is concave, $t\mapsto\theta(e^t)$ is convex on $\R$, and $\theta(s)/s\to0$ as $s\to\infty$.
\end{definition}

The convexity of $\theta(e^t)$ means that $s\theta'(s)$ is nondecreasing, where $\theta'$ is the right derivative. Since $\theta'$ is nonincreasing, it follows that $\theta'$ has no jumps; so $\theta$ is continuously differentiable on $(0,\infty)$. For every $\beta>0$ there is a regular growth function that equals $s(\log s)^{-\beta}$ for large $s$; see Remark~\ref{rem:examples}. In this case the integral in the next theorem diverges if and only if $\beta\le1$.

\begin{theorem}\label{thm:main}
Let $\theta$ be a regular growth function with $\int_1^\infty\theta(s)s^{-2}\,ds=\infty$. There is an operator $T$ on $\ell^2$ with $\sigma(T)=[-1,1]$ and $\|e^{isT}\|\le e^{\theta(|s|)}$ for all $s\in\R$ such that $e^{isT}$ is transitive for every real $s\ne0$. In particular, $T$ is transitive.
\end{theorem}

So $(e^{isT})_{s\in\R}$ is a norm continuous group in which all operators except the identity are transitive. For the powers of one operator we obtain the following statement.

\begin{corollary}\label{cor:powers}
Let $\theta$ be as in Theorem~\ref{thm:main}, and let $\Gamma$ be the circle $\T$ or a closed arc of $\T$ with more than one point. There is an invertible operator $U$ on $\ell^2$ with $\sigma(U)=\Gamma$ and $\|U^n\|\le e^{\theta(|n|)}$ for all $n\in\Z$ such that $U^n$ is transitive for every $n\in\Z$, $n\ne0$.
\end{corollary}

If $\|U^n\|\le e^{\theta(|n|)}$ for all $n\in\Z$, then $\sigma(U)\subseteq\T$, and if $\sigma(U)$ is not connected, then $U$ is not transitive because of the Riesz projections. So the sets $\Gamma$ in the corollary are exactly the spectra with more than one point that can occur. The condition on the integral is necessary in the theorem and in the corollary, by Theorem~\ref{thm:wermer}. In particular we obtain the following equivalence.

\begin{corollary}\label{cor:iff}
For a regular growth function $\theta$ the following statements are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $\int_1^\infty\theta(s)s^{-2}\,ds<\infty$.
\item No invertible operator $U$ on a Banach space whose spectrum has more than one point and for which $\|U^n\|\le e^{\theta(|n|)}$ for all $n\in\Z$ is transitive.
\item No invertible operator $U$ on $\ell^2$ with $\sigma(U)=\T$ and $\|U^n\|\le e^{\theta(|n|)}$ for all $n\in\Z$ is transitive.
\end{enumerate}
\end{corollary}

As far as we know, Theorem~\ref{thm:main} and its corollaries are new, and no operators with these properties were known on any Banach space. For the resolvent we obtain the following estimate.

\begin{corollary}\label{cor:resolvent}
Let $\theta$ and $T$ be as in Theorem~\ref{thm:main} and $L(y)=\sup_{s\ge0}(\theta(s)-ys)$ for $y>0$. Then
\[
\|(z-T)^{-1}\|\le\frac2{|y|}\,e^{L(|y|/2)}\qquad(y=\operatorname{Im}z\ne0).
\]
In particular, for every $c>0$ there are a transitive operator $T$ on $\ell^2$ with $\sigma(T)=[-1,1]$ and a number $C$ with $\|(z-T)^{-1}\|\le C\exp\exp(c/|\operatorname{Im}z|)$ for $0<|\operatorname{Im}z|\le1$.
\end{corollary}

By \cite[Theorem~6]{LM62} an operator $T$ whose spectrum is real and has more than one point is not transitive if $\|(z-T)^{-1}\|\le M(|\operatorname{Im}z|)$ for $0<|\operatorname{Im}z|\le1$, where $M$ is nonincreasing and $\int_0^1\log^+\log M(y)\,dy<\infty$. Here $\log\log M(y)=c/y$ is a borderline case. For the separation of the spectrum this case is covered by the first example in \cite{LM62}, with a suitable class of functions; new is the transitivity.

\subsection*{Operators whose spectrum is one point}
Let $\sigma(U)=\{1\}$. If $\|U^n\|=O(|n|^k)$ for $|n|\to\infty$, then $(U-1)^{k+1}=0$ by the theorem of Gelfand and Hille; see \cite{Zem94}. So $U$ is not transitive, unless the space has dimension $1$; this is also a part of Wermer's theorem, see \cite[Theorem~1.3]{Atz84}. Here polynomial growth is the limit: let $\theta:[0,\infty)\to[0,\infty)$ be nondecreasing with $\theta(1)>0$ and $\theta(s)/\log s\to\infty$ for $s\to\infty$. Then there is an invertible operator $U$ on $\ell^2$ with $\sigma(U)=\{1\}$ and $\|U^n\|\le e^{\theta(|n|)}$ for all $n\in\Z$ such that $U^n$ is transitive for every $n\ne0$; see Remark~\ref{rem:point}. This also follows from the existence of transitive operators whose powers decay arbitrarily fast \cite[Lemma~7.1]{Tom26a}, \cite{TM26}.

So for bounds that are the same in both directions there are two thresholds. Without an assumption on the spectrum the threshold is polynomial growth: a bound for $\|U^n\|$, $n\in\Z$, by a power of $|n|$ implies that $U$ is not transitive if the space has dimension at least $2$, and a bound $e^{\theta(|n|)}$ with $\theta(s)/\log s\to\infty$ does not. If the spectrum has more than one point and $\theta$ is regular, the threshold is the convergence of $\sum_n\theta(n)/n^2$. For bounds that are different in the two directions the situation is not the same; see Subsection~\ref{ss:asym}.

\subsection*{The proof}
The operator $T$ is a multiple of a strong limit $T_0$ of nilpotent operators $S_k$ on finite-dimensional spaces $E_k$. The space $E_{k+1}$ contains $D_k$ copies of $E_k$ and possibly a further summand $R_k$, and a vector $x\in E_k$ is identified with $2^{-1/2}(x,0,\dots,0,x;0)\in E_{k+1}$; so it lives in the first and in the last copy. The operator $S_{k+1}$ is close to the orthogonal sum of copies of $S_k$ and of a self-adjoint operator $N_k$ on $R_k$ with $\sigma(N_k)\subseteq\sigma(T_0)$. Therefore the operators $S_k$ converge, and the operators $N_k$ produce the spectrum.

Transitivity is obtained as follows. Let $\cW(E_k)$ be the set of all operators $q(S_k)$ of norm at most $1$, where $q$ is a polynomial divisible by $z^2$. Although $S_{k+1}$ is close to a sum of copies of $S_k$, polynomials with large coefficients can distinguish the copies: on the sum of the copies $S_{k+1}$ is close to an operator $W$ such that $W^d$, $d=\dim E_k$, is a very small multiple of an operator that is close to $S_k$ on the first copy, to $\frac12S_k$ on the last copy and to $0$ on all others (Lemma~\ref{lem:chain}). This has two consequences. If $R_k=0$ and $x,y\in E_{k+1}$ are such that $x$ has a nonzero component in the first copy and $y$ in the last one, then $\ip{Bx}y\ne0$ for some $B\in\cW(E_{k+1})$ (Lemma~\ref{lem:detect}). And for all $B_-,B_+\in\cW(E_k)$ there is an operator in $\cW(E_{k+1})$ that is close to $B_-$ on the first copy, to $B_+$ on the last one and to $0$ elsewhere (Proposition~\ref{prop:lift}). By the second fact a lower estimate for $\operatorname{Re}\ip{Bx}y$ passes from $E_{k+1}$ to all later spaces $E_n$ with almost the same constants; see~\eqref{eq:prop}. Moreover, for given $s\ne0$ the operators in $\cW(E_n)$ that are used here can be written as $q(e^{isS_n})$ with polynomials $q$ for which $q(e^{isx})$ is small for all $x\in\sigma(T_0)$, and then they are close to $q(e^{isT_0})$ (Lemmas~\ref{lem:small} and~\ref{lem:cert}). If $x$ belongs to an invariant subspace of $e^{isT_0}$ and $y$ to its orthogonal complement, then $\ip{q(e^{isT_0})x}y=0$. So the lower estimate shows that $x=0$ or $y=0$.

This is the construction of \cite{A5} in the form of Liu and Guo \cite{LG26}, with the addition of normal summands and of polynomials that are small on the spectrum as in \cite{NK26,Tom26b}. In Sections~\ref{sec:join} and~\ref{sec:operator} we follow \cite[Section~4]{Tom26b} for the lattice with two elements; we give all proofs, so that the paper does not depend on unpublished work. New are the nilpotent operators in Section~\ref{sec:blocks}, the control of the growth of the groups $e^{isS_k}$ in the later sections, and the use of polynomials in $e^{isT_0}$ instead of polynomials in $T_0$.

For the growth we need two facts. First, let $S$ be a nilpotent operator on a space of fixed finite dimension. The norm of $e^{isS}$ grows at most like a fixed power of $|s|$, while $\theta(s)/\log s\to\infty$. So a bound $\|e^{isS}\|\le e^{\theta(|s|)}$ has to be checked only for bounded $s$, and it holds up to a factor close to $1$ for all nilpotent operators that are close to $S$ (Lemma~\ref{lem:semi}). In the construction all perturbations can be chosen small after the dimension is fixed.

Second, there must be nilpotent operators $V$ with $\|e^{isV}\|\le e^{\theta(|s|)}$ that are arbitrarily close to self-adjoint operators $H$ of norm one. In the proof of \cite[Theorem~2]{LM62} Lyubich and Macaev used the operator $-i\,d/dx$ on the space $L^2(\R,\omega^2dx)$, $\omega(x)=e^{\theta(|x|)}$, which generates the group of translations. We consider this operator for the dual weight and on finite-dimensional spaces: let $V_n=-i\,d/dx$ on the space of polynomials of degree less than $n$ with the norm of $L^2(\R,\omega^{-2}dx)$. Then $V_n$ is nilpotent, and the translation $e^{isV_n}$ has norm at most $e^{\theta(|s|)}$. The imaginary part of $V_n$ is a compression of the multiplication by $-\sgn(x)\theta'(|x|)$, and it is small if $\theta'$ is small. The question is whether the norms of the operators $V_n$ are unbounded. This is the case if and only if the integral of $\theta(s)s^{-2}$ diverges. We need only one direction (Lemma~\ref{lem:block}); the other one, for the supremum norm in place of the $L^2$-norm, is a theorem of Nevai and Totik \cite{NT86}, see \cite[Theorem~7.3]{Lub07}; for the $L^2$-norm it follows from the Poisson formula and Jensen's inequality. The condition on the integral is the same as in the approximation problem of Bernstein.

Section~\ref{sec:blocks} contains these two facts, Section~\ref{sec:join} describes one step of the construction, and Section~\ref{sec:operator} the operator. In Section~\ref{sec:proofs} we prove Theorem~\ref{thm:main} and its corollaries. Section~\ref{sec:questions} contains remarks and questions.

\section{Weighted polynomials and nilpotent operators}\label{sec:blocks}

\subsection{Regular growth functions}
In this section $\theta$ is an arbitrary regular growth function with
\begin{equation}\label{eq:div}
\int_1^\infty\theta(s)s^{-2}\,ds=\infty .
\end{equation}
The results will also be applied to other functions of this kind.

\begin{lemma}\label{lem:theta}
The function $\theta$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\theta(s+t)\le\theta(s)+\theta(t)$ for $s,t\ge0$, and $\theta(s)/\log s\to\infty$ as $s\to\infty$.
\item For $a>0$ let $\eta(s)=\theta(s+a)-\theta(a)$. Then $\eta$ is a regular growth function that satisfies~\eqref{eq:div}, $\eta\le\theta$, and $\eta$ is Lipschitz continuous with the constant $\theta'(a)$. Moreover, $\theta'(a)\to0$ as $a\to\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A concave function on $[0,\infty)$ that vanishes at $0$ is subadditive. Let $\psi(t)=\theta(e^t)$. Then $\int_0^\infty\psi(t)e^{-t}\,dt=\infty$ by~\eqref{eq:div}. Since $\psi$ is convex, $\psi(t)/t$ has a limit in $(-\infty,\infty]$ as $t\to\infty$, and if this limit were finite, the integral would converge.

(b) The function $\eta$ is concave and nondecreasing, $\eta(0)=0$, and $\eta\le\theta$ by~(a). The derivative of $t\mapsto\eta(e^t)$ is
\[
e^t\theta'(e^t+a)=\frac{e^t}{e^t+a}\cdot(e^t+a)\theta'(e^t+a),
\]
a product of two nonnegative nondecreasing functions. So $\eta(e^t)$ is convex. Since $\theta(s)-\theta(a)\le\eta(s)\le\theta(s)$, $\eta$ satisfies~\eqref{eq:div} and $\eta(s)/s\to0$. As $\theta$ is concave and nondecreasing, it is Lipschitz continuous on $[a,\infty)$ with the constant $\theta'(a)$, and $\theta'(a)\le\theta(a)/a\to0$.
\end{proof}

\begin{remark}\label{rem:examples}
Let $s_1>0$, and let $\theta:[s_1,\infty)\to(0,\infty)$ be concave and nondecreasing such that $s\theta'(s)$ is nondecreasing, $\theta(s)/s\to0$ and $0<s_1\theta'(s_1)\le\theta(s_1)$. Then $\theta$ can be extended to a regular growth function. To see this, let $n_1=s_1\theta'(s_1)$ and $s_0=s_1\exp(1-\theta(s_1)/n_1)\le s_1$, and put $\theta(s)=n_1s/s_0$ on $[0,s_0]$ and $\theta(s)=n_1(1+\log(s/s_0))$ on $[s_0,s_1]$. This applies to $\theta(s)=s(\log s)^{-\beta}$, $\beta>0$, and to $\theta(s)=s/(\log s\log\log s)$ if $s_1$ is large.
\end{remark}

\subsection{Differentiation of polynomials}
The next lemma is essentially known. For the weight $e^{-\theta(|x|)/4}$ Bernstein's approximation problem has a positive answer: the polynomials are dense in the space of all continuous functions $f$ on $\R$ with $f(x)e^{-\theta(|x|)/4}\to0$ as $|x|\to\infty$, with the norm $\sup_x|f(x)|e^{-\theta(|x|)/4}$. This is due to Carleson and, implicitly, to Izumi and Kawata; see \cite[Theorem~1.4]{Lub07}. If a polynomial $p$ is close to the function $(x-i)^{-1}$ in this space, then a multiple of $1-(x-i)p(x)$ has the properties in the lemma. We give a short direct proof.

\begin{lemma}\label{lem:product}
For every $M>0$ there is a polynomial $P$ with $|P(x)|\le e^{\theta(|x|)/2}$ for all $x\in\R$ and $|P(i)|\ge M$.
\end{lemma}
\begin{proof}
Let $n(r)=r\theta'(r)$ for $r>0$. This function is nondecreasing and continuous. Since $\theta$ is concave and $\theta(0)=0$,
\begin{equation}\label{eq:nr}
\frac{n(r)}r=\theta'(r)\le\theta'(x)\le\frac{\theta(x)}x\qquad(0<x\le r).
\end{equation}
So $n(r)\le\theta(r)\to0$ as $r\to0$. Moreover $n(r)\to\infty$ as $r\to\infty$, since otherwise $\theta(s)=O(\log s)$. For $k=1,2,\dots$ let $r_k>0$ be the least number with $n(r_k)=4k$. The number of all $k$ with $r_k\le r$ is the integral part of $n(r)/4$. Let $P_m(z)=\prod_{k=1}^m(1-iz/r_k)$. Then $P_m(0)=1$.

Let $x>0$. Since $\frac12\log(1+x^2/r_k^2)=\int_{r_k}^\infty\frac{x^2}{r(r^2+x^2)}\,dr$, we have
\[
\log|P_m(\pm x)|=\sum_{k=1}^m\int_{r_k}^\infty\frac{x^2}{r(r^2+x^2)}\,dr\le\frac14\int_0^\infty\frac{n(r)}r\cdot\frac{x^2}{r^2+x^2}\,dr .
\]
The integral over $[0,x]$ is at most $\int_0^x\theta'(r)\,dr=\theta(x)$. By~\eqref{eq:nr} the integral over $[x,\infty)$ is at most $\frac{\theta(x)}x\int_x^\infty\frac{x^2}{r^2}\,dr=\theta(x)$. So $|P_m(\pm x)|\le e^{\theta(x)/2}$.

On the other hand, $|P_m(i)|=\prod_{k=1}^m(1+1/r_k)\ge\sum_{k=1}^m1/r_k$, and
\[
\sum_{k=1}^\infty\frac1{r_k}=\sum_{k=1}^\infty\int_{r_k}^\infty\frac{dr}{r^2}\ge\int_1^\infty\Bigl(\frac{n(r)}4-1\Bigr)\frac{dr}{r^2}.
\]
This is infinite, because $\int_1^Rn(r)r^{-2}\,dr=\int_1^R\theta'(r)r^{-1}\,dr\ge-\theta(1)+\int_1^R\theta(r)r^{-2}\,dr$ for $R>1$.
\end{proof}

\begin{lemma}\label{lem:block}
For every $\delta>0$ there are a nilpotent operator $V$ and a self-adjoint operator $H$ on a finite-dimensional Hilbert space with
\[
\|V-H\|\le\delta,\qquad\|H\|=1\in\sigma(H),\qquad\|e^{isV}\|\le e^{\theta(|s|)}\quad(s\in\R).
\]
\end{lemma}
\begin{proof}
Choose $a>0$ with $\theta'(a)\le\delta$, and let $\eta$ be as in Lemma~\ref{lem:theta}(b), $\omega(x)=e^{\eta(|x|)}$ for $x\in\R$ and $\|f\|^2=\int_\R|f|^2\omega^{-2}\,dx$. By Lemma~\ref{lem:theta}(a), applied to $\eta$, this is finite for polynomials $f$, and $c_0=\int_\R e^{-\eta(|x|)}\,dx<\infty$. Let $\cP_n$ be the space of polynomials of degree less than $n$ with this norm, and let $V_nf=-if'$ for $f\in\cP_n$. This is a nilpotent operator on $\cP_n$, and by Taylor's formula
\begin{equation}\label{eq:shift}
(e^{i\zeta V_n}f)(x)=f(x+\zeta)\qquad(\zeta\in\C).
\end{equation}

\emph{Growth.} The following estimate is that of \cite[p.~454]{LM62}, for the weight $\omega^{-1}$ instead of $\omega$. Since $\eta$ is nondecreasing and subadditive, $\omega(x)\le\omega(x-s)e^{\eta(|s|)}$. So
\[
\|e^{isV_n}f\|^2=\int_\R|f(x)|^2\omega(x-s)^{-2}\,dx\le e^{2\eta(|s|)}\|f\|^2\qquad(s\in\R).
\]

\emph{Imaginary part.} The function $\omega^{-2}$ is locally Lipschitz. Its derivative is equal to $-2\sgn(x)\eta'(|x|)\omega^{-2}$ for $x\ne0$. For $f,g\in\cP_n$ integration by parts gives
\[
\ip{V_nf}g-\ip f{V_ng}=-i\int_\R(f\bar g)'\omega^{-2}\,dx=-2i\int_\R f\bar g\,\sgn(x)\eta'(|x|)\,\omega^{-2}\,dx .
\]
Since $0\le\eta'\le\delta$, we get $\|V_n-V_n^*\|\le2\delta$. So $\|V_n-H_n\|\le\delta$ for $H_n=\frac12(V_n+V_n^*)$.

\emph{The norms $\|V_n\|$ are unbounded.} Suppose that $\|V_n\|\le c$ for all $n$. Then $\int_\R|f(x+iy)|^2\omega(x)^{-2}\,dx\le e^{2c|y|}\|f\|^2$ for all polynomials $f$ and all $y\in\R$, by~\eqref{eq:shift}. Let $P$ be a polynomial with $|P|\le e^{\eta(|x|)/2}$ on $\R$. Then $\|P\|^2\le c_0$. Since $|P|^2$ is subharmonic and $\omega(x)\le e^{\eta(1)}$ for $|x|\le1$,
\[
|P(i)|^2\le\frac1\pi\int_{|z-i|\le1}|P|^2\,dA\le\frac{e^{2\eta(1)}}\pi\int_0^2\int_\R|P(x+iy)|^2\omega(x)^{-2}\,dx\,dy\le\frac{2c_0}\pi e^{2\eta(1)+4c}.
\]
This contradicts Lemma~\ref{lem:product}, applied to $\eta$.

\emph{Normalization.} It follows that $\|H_n\|\ge1$ for some $n$. The operator $f(x)\mapsto f(-x)$ is unitary on $\cP_n$ and transforms $V_n$ into $-V_n$, and hence $H_n$ into $-H_n$. So $\|H_n\|\in\sigma(H_n)$. Let $V=V_n/\|H_n\|$ and $H=H_n/\|H_n\|$. Then $\|V-H\|\le\delta$ and $\|e^{isV}\|\le e^{\eta(|s|/\|H_n\|)}\le e^{\theta(|s|)}$.
\end{proof}

\subsection{The growth of the groups}\label{ss:growth}
Let
\[
\Sigma=[-\tfrac12,\tfrac12].
\]
For a nilpotent operator $X$ on a finite-dimensional Hilbert space let $\sg(X)\in[0,\infty]$ be the infimum of all numbers $g\ge0$ with
\begin{equation}\label{eq:g}
\|e^{isX}\|\le\exp\bigl(\theta(|s|)+g\min(|s|,1)\bigr)\qquad\text{for all }s\in\R .
\end{equation}
If $\sg(X)<\infty$, then~\eqref{eq:g} holds for $g=\sg(X)$. So $\sg(X)=0$ is the bound that we want, and $\sg(X)$ measures by how much it is violated. We have $\sg(0)=0$ and $\sg(X_1\oplus X_2)=\max(\sg(X_1),\sg(X_2))$ for orthogonal sums.

\begin{lemma}\label{lem:semi}
Let $m\ge1$ and $c>0$. There is a number $C$, depending only on $m$, $c$ and $\theta$, such that $\sg(X')\le\sg(X)+C\|X'-X\|$ for all nilpotent operators $X,X'$ of norm at most $c$ on a Hilbert space of dimension $m$. In particular, $\sg(X')\le C\|X'\|<\infty$.
\end{lemma}
\begin{proof}
We may assume $\sg(X)<\infty$. Since $X'^m=0$, $\|e^{isX'}\|\le\sum_{l<m}(c|s|)^l$, and by Lemma~\ref{lem:theta}(a) there is $s_0\ge1$, depending on $m$ and $c$, with $\|e^{isX'}\|\le e^{\theta(|s|)}$ for $|s|\ge s_0$. For $|s|\le s_0$ we have
\[
\|e^{isX'}-e^{isX}\|\le|s|e^{c|s|}\|X'-X\|\le C\min(|s|,1)\|X'-X\|\qquad\text{with }C=s_0e^{cs_0}.
\]
The spectral radius of $e^{isX}$ is $1$, so $\|e^{isX}\|\ge1$, and
\[
\|e^{isX'}\|\le\|e^{isX}\|\bigl(1+C\min(|s|,1)\|X'-X\|\bigr)\le\exp\bigl(\theta(|s|)+(\sg(X)+C\|X'-X\|)\min(|s|,1)\bigr).\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:normal}
Let $Z\subset\Sigma$ be finite and nonempty and let $\nu>0$. There are a nilpotent operator $V_R$ and a self-adjoint operator $N$ on a finite-dimensional Hilbert space $R$ with $\|V_R-N\|\le\nu$, $Z\subseteq\sigma(N)\subseteq\Sigma$ and $\sg(V_R)=0$.
\end{lemma}
\begin{proof}
Let $V$ and $H$ be as in Lemma~\ref{lem:block} for $\delta=\nu$, and take for $V_R$ and $N$ the orthogonal sums of the operators $\zeta V$ and $\zeta H$, $\zeta\in Z$. We have $\zeta\in\sigma(\zeta H)\subseteq\Sigma$ and $\|e^{is\zeta V}\|\le e^{\theta(|s\zeta|)}\le e^{\theta(|s|)}$ for $s\in\R$.
\end{proof}

\section{Joining the copies}\label{sec:join}

\subsection{Functions with small values on the spectrum}
For an entire function $F(z)=\sum_{l\ge0}a_lz^l$ let $|F|_1=\sum_{l\ge1}l|a_l|$. If $|F|_1<\infty$, then telescoping the powers gives
\begin{equation}\label{eq:price}
\|F(X)-F(Y)\|\le|F|_1\|X-Y\|\qquad(\|X\|,\|Y\|\le1).
\end{equation}
For a real number $s\ne0$ let $\cE_s$ be the set of all functions $F(z)=q(e^{isz})$, where $q$ is a polynomial with $q(1)=0$. So $F(0)=0$, $F(X)=q(e^{isX})$ for every operator $X$, and $|F|_1<\infty$, because $|e^{i\lambda z}|_1=|\lambda|e^{|\lambda|}$ for $\lambda\in\R$. We write $F\equiv p\pmod{z^m}$ if $F-p$ has a zero of order at least $m$ at $0$.

\begin{lemma}\label{lem:small}
Let $\cQ$ be a bounded subset of a finite-dimensional space of polynomials $p$ with $p(0)=0$, let $K\subset\R\setminus\{0\}$ be compact, and let $m\ge1$ and $\varepsilon'>0$. There is a constant $C$ such that for every $p\in\cQ$ and every $s\in K$ there is $F\in\cE_s$ with $F\equiv p\pmod{z^m}$, $\sup_\Sigma|F|\le\varepsilon'$ and $|F|_1\le C$.
\end{lemma}
\begin{proof}
Let $\beta_s(z)=e^{isz}-1$. Since $\beta_s$ has at $0$ a zero of order one, for $p\in\cQ$ and $s\in K$ there is exactly one polynomial $p_s$ of degree less than $m$ with $p_s(0)=0$ and $p_s\circ\beta_s\equiv p\pmod{z^m}$. Its coefficients can be computed successively. They depend continuously on $s\ne0$ and linearly on $p$, and hence they are bounded for $p\in\cQ$ and $s\in K$. So there is a constant $c$ with $|p_s(w)|\le c|w|$ for $|w|\le2$, $p\in\cQ$ and $s\in K$.

Let $h(w)=1+\frac w2$ and $H_j=1-(1-h^j)^m$ for $j\ge1$. Since $w$ divides $1-h^j$, $w^m$ divides $H_j-1$, and hence $(p_sH_j)\circ\beta_s\equiv p\pmod{z^m}$. If $w=\beta_s(x)$ with $x\in\R$, then $|1+w|=1$, so $|w|\le2$, $|h(w)|^2=1-|w|^2/4$ and $|H_j(w)|\le1+2^m$. For $0<r\le2$ and $|w|\ge r$ we even have $|H_j(w)|\le(1+t^j)^m-1$ with $t=(1-r^2/4)^{1/2}<1$. Hence
\[
\sup_{x\in\R}|(p_sH_j)(\beta_s(x))|\le\max\bigl(cr(1+2^m),\,2c((1+t^j)^m-1)\bigr).
\]
We choose first $r$ and then $j$ such that the right side is at most $\varepsilon'$, and put $F=(p_sH_j)\circ\beta_s$. Then $F(z)=q(e^{isz})$ with $q(w)=(p_sH_j)(w-1)$. For $p\in\cQ$ and $s\in K$ these polynomials $q$ have bounded degrees and bounded coefficients, so the numbers $|F|_1$ are bounded.
\end{proof}

\subsection{Many copies of a nilpotent operator}
A nilpotent operator $A$ on a space of dimension $d\ge1$ is \emph{cyclic} if there is a vector $b$ such that $b,Ab,\dots,A^{d-1}b$ is a basis; this holds if and only if $A^{d-1}\ne0$. Every nilpotent operator on a finite-dimensional Hilbert space is a limit of cyclic nilpotent operators: in an orthonormal basis in which it is strictly triangular, replace the zeros next to the diagonal by small nonzero numbers.

The next lemma gives an operator $W$ close to $A\oplus\dots\oplus A$ whose power $W^d$ is a small multiple of an operator $Y$ that acts almost like $A$ on the first copy, like $\frac12A$ on the last copy and like $0$ on the others.

\begin{lemma}\label{lem:chain}
Let $A$ be a cyclic nilpotent operator on a Hilbert space $E$ of dimension $d\ge2$, let $\tau>0$ and $\|A\|+\tau<1$. For all sufficiently large $D$ there is an operator $Y$ on $E^D$ such that for all sufficiently small $\lambda>0$ there is a cyclic nilpotent operator $W=W_\lambda$ on $E^D$ with
\[
W^d=\lambda Y,\qquad\|W-X\|<\tau,\qquad\|Y\|\le1,\qquad\|Y-Y_0\|\le2\tau,
\]
where $X=A^{\oplus D}$ and $Y_0=\diag(A,0,\dots,0,\frac12A)$, and $W_\lambda\to X$ as $\lambda\to0$. Moreover, if $dD\ge2d^2+2$ and the first component $\xi_0$ of $\xi\in E^D$ is not $0$, then every vector $(0,\dots,0,x)$, $x\in E$, is of the form $q(W)\xi$ with $q\in z^2\C[z]$.
\end{lemma}
\begin{proof}
There are $D_0$ and, for every $D\ge D_0$, numbers $a_0=1$, $a_{D-1}=\frac12$ and $|a_j|\le\tau$ for $0<j<D-1$ with
\begin{equation}\label{eq:cancel}
\prod_{j=0}^{D-1}(1-a_jz)\equiv1\pmod{z^d}.
\end{equation}
Indeed, start with $(1-z)(1-\frac12z)$. If a product of such factors has the form $1+c'z^k+O(z^{k+1})$, $1\le k<d$, choose an integer $m>|c'|/\tau^k$ and multiply the product by $(1-\frac{c'}mz^k)^m=1-c'z^k+O(z^{k+1})$; the factors $1-\frac{c'}mz^k$ are products of the $k$ factors $1-\alpha z$, $\alpha^k=c'/m$, and $|\alpha|<\tau$. After the steps $k=1,\dots,d-1$ add factors with $a_j=0$.

Let $(Y\xi)_j=a_jA\xi_j+\tau\xi_{j-1}$ with $\xi_{-1}=0$. Then $Y$ commutes with $X$, $\|Y\|\le\|A\|+\tau\le1$ and $\|Y-Y_0\|\le2\tau$. The operator $Y-a_jX$ maps vectors with $\xi_0=\dots=\xi_{j-1}=0$ to vectors with $\xi_0=\dots=\xi_j=0$. Hence $\prod_j(Y-a_jX)=0$. If we expand the product, the coefficient of $X^kY^{D-k}$ is the coefficient of $z^k$ in~\eqref{eq:cancel}, and $X^d=0$; so $Y^D=0$.

Let $b$ be cyclic for $A$ and $e_{rs}=X^rY^s(b,0,\dots,0)$ for $0\le r<d$, $0\le s<D$. The component of $e_{rs}$ with index $s$ is $\tau^sA^rb$ and those with larger index vanish, so the vectors $e_{rs}$ form a basis. Let $We_{rs}=e_{r+1,s}$ for $r<d-1$ and $We_{d-1,s}=\lambda e_{0,s+1}$, with $e_{0,D}=0$. Then $W$ is nilpotent and cyclic, $W^de_{rs}=\lambda e_{r,s+1}=\lambda Ye_{rs}$ (for $s=D-1$ both sides are $0$), and $W\to X$ as $\lambda\to0$, because $Xe_{d-1,s}=0$.

For the last claim, note that $W^{d^2}=\lambda^dY^d$. The first component of $Y^d\xi$ is $A^d\xi_0=0$, and $Y^d(0,\dots,0,x)=(0,\dots,0,(\frac12A)^dx)=0$. So $\xi\notin\ran W^{d^2}$ if $\xi_0\ne0$, and $(0,\dots,0,x)\in\ker W^{d^2}$. Let $f$ be a cyclic vector of $W$. Since $W$ is nilpotent, $\xi=W^jg(W)f$ with $j<d^2$ and a polynomial $g$ with $g(0)\ne0$. As $g(W)$ is invertible with inverse in $\C[W]$, $\{q(W)\xi:q\in z^2\C[z]\}=\ran W^{j+2}\supseteq\ran W^{dD-d^2}=\ker W^{d^2}$, because $j+2\le dD-d^2$.
\end{proof}

\subsection{Models}
A \emph{model} is a pair $(E,S)$ of a Hilbert space $E$ of finite dimension $d\ge3$ and a cyclic nilpotent operator $S$ on $E$ with $\|S\|<1$. Let $\cW(E)$ be the set of all operators $q(S)$ with $q\in z^2\C[z]$ and $\|q(S)\|\le1$. One can take $q=\sum_{l=2}^{d-1}t_lz^l$, and the coefficients that occur are bounded, because $S^2,\dots,S^{d-1}$ are linearly independent. The factor $z^2$ is needed because the polynomials $\lambda_\pm$ in the proof of Proposition~\ref{prop:lift} have degree $2$; it does no harm, because transitivity can be tested with such polynomials.

Let $D\ge2$ and let $R$ be a finite-dimensional Hilbert space, possibly $\{0\}$. We write the elements of $E'=E^D\oplus R$ as $x=(x_0,\dots,x_{D-1};x_R)$ and put
\begin{gather*}
J:E\to E',\quad Jx=2^{-1/2}(x,0,\dots,0,x;0),\\
\Delta(B_-,B_+)=\diag(B_-,0,\dots,0,B_+)\oplus0_R\quad(B_-,B_+\in\cB(E)),\\
L_\pm:E'\to E,\quad L_-x=\sqrt2\,x_0,\quad L_+x=\sqrt2\,x_{D-1}.
\end{gather*}
$J$ is an isometry, $L_\pm J=1$, and for $x,y\in E'$
\begin{gather}
\|L_-x\|^2+\|L_+x\|^2\le2\|x\|^2,\label{eq:energy}\\
\ip{\Delta(B_-,B_+)x}y=\tfrac12\bigl(\ip{B_-L_-x}{L_-y}+\ip{B_+L_+x}{L_+y}\bigr).\label{eq:average}
\end{gather}

\begin{proposition}\label{prop:lift}
Let $(E,S)$ be a model, $d=\dim E$, let $K\subset\R\setminus\{0\}$ be compact, and let $\gamma,\delta,\varepsilon'>0$. There are $D$ with $dD\ge2d^2+2$, a model $(E^D,W)$ as in Lemma~\ref{lem:chain} with $A=S$, $\|W-S^{\oplus D}\|<\gamma$ and $\sg(W)\le\sg(S)+\gamma$, and numbers $\nu>0$ and $C$ such that the following holds. Let $R$ be a finite-dimensional Hilbert space, let $N$ be a self-adjoint operator on $R$ with $\sigma(N)\subseteq\Sigma$, and let $(E',S')$ be a model on $E'=E^D\oplus R$ with $\|S'-W\oplus N\|<\nu$. Then for all $B_-,B_+\in\cW(E)$ and all $s\in K$ there is $F\in\cE_s$ with
\begin{equation}\label{eq:lift}
|F|_1\le C,\quad\sup_\Sigma|F|\le\varepsilon',\quad F(S')\in\cW(E'),\quad\|F(S')-\Delta(B_-,B_+)\|<\delta .
\end{equation}
\end{proposition}
\begin{proof}
We may assume $\delta\le1$. The polynomials $\lambda_-(t)=2t^2-t$ and $\lambda_+(t)=4t-4t^2$ vanish at $0$, and $\lambda_-(1)=\lambda_+(\frac12)=1$, $\lambda_-(\frac12)=\lambda_+(1)=0$. For $B_\pm=\sum_{l=2}^{d-1}t^\pm_lS^l$ in $\cW(E)$ let $\sum_{r=1}^2a_{lr}t^r=t^-_l\lambda_-(t)+t^+_l\lambda_+(t)$. This polynomial has the value $t^-_l$ at $1$ and $t^+_l$ at $\frac12$. The numbers $a_{lr}$ are bounded by a constant that depends only on the model.

Let $\tau>0$ be small, in particular $\|S\|+\tau<1$. Lemma~\ref{lem:chain} gives $D$ with $dD\ge2d^2+2$, $Y$, and for small $\lambda>0$ the operators $W=W_\lambda$. Let
\[
q_0(z)=\sum_{l=2}^{d-1}\sum_{r=1}^2a_{lr}\lambda^{-r}z^{l+(d-1)r}.
\]
Since $W^d=\lambda Y$ and $l\ge2\ge r$, $\lambda^{-r}W^{l+(d-1)r}=W^{l-r}Y^r$. The operators $X=S^{\oplus D}$, $Y$, $Y_0=\diag(S,0,\dots,0,\frac12S)$ and $W$ are contractions, so $\|W^{l-r}Y^r-X^{l-r}Y_0^r\|\le(l+r)\tau$. Moreover $X^{l-r}Y_0^r=\diag(S^l,0,\dots,0,2^{-r}S^l)$, and $\sum_{l,r}a_{lr}X^{l-r}Y_0^r=\diag(B_-,0,\dots,0,B_+)$. Hence
\[
\|q_0(W)-\diag(B_-,0,\dots,0,B_+)\|\le\tau\sum_{l,r}|a_{lr}|(l+r)<\delta/8
\]
if $\tau$ is small, depending only on the model and $\delta$. We fix $\tau$, $D$ and $Y$ in this way. Then we choose $\lambda$ so small that $\|W-X\|<\gamma$, $\|W\|<1$ and $\sg(W)\le\sg(X)+\gamma=\sg(S)+\gamma$; this is possible by Lemma~\ref{lem:semi}, since $W_\lambda\to X$ on the fixed space $E^D$.

The polynomials $q_0$, for all $B_-,B_+\in\cW(E)$, form a bounded subset of a finite-dimensional subspace of $z^2\C[z]$. By Lemma~\ref{lem:small} there is a constant $C$, and for each of these polynomials and every $s\in K$ there is $F_0\in\cE_s$ with $F_0\equiv q_0\pmod{z^{dD}}$, $|F_0|_1\le C$ and $\sup_\Sigma|F_0|\le\min(\varepsilon',\delta/8)$. We have $F_0(W)=q_0(W)$, because $W^{dD}=0$. Choose $\nu>0$ with $C\nu<\delta/8$, and let $R,N,S'$ be as in the statement. Then $\|F_0(N)\|\le\delta/8$, so $\|F_0(W\oplus N)-\Delta(B_-,B_+)\|\le\delta/8$, and by~\eqref{eq:price} $\|F_0(S')-\Delta(B_-,B_+)\|<\delta/4$. In particular $\|F_0(S')\|\le1+\delta/4$. Let $F=F_0/(1+\delta/4)$. Then $\|F(S')\|\le1$ and $\|F(S')-\Delta(B_-,B_+)\|<\delta/2$. Since $F$ has a zero of order at least $2$ at $0$ and $S'$ is nilpotent, $F(S')=q(S')$ with a polynomial $q\in z^2\C[z]$. This proves~\eqref{eq:lift}.
\end{proof}

\section{The operator}\label{sec:operator}

We prove the following proposition, from which Theorem~\ref{thm:main} follows easily.

\begin{proposition}\label{prop:T}
Let $\theta$ be a regular growth function that satisfies~\eqref{eq:div}, and let $\varepsilon>0$. There is an operator $T_0$ on $\ell^2$ with $\sigma(T_0)=\Sigma=[-\frac12,\frac12]$ and
\begin{equation}\label{eq:growth}
\|e^{isT_0}\|\le\exp\bigl(\theta(|s|)+\varepsilon\min(|s|,1)\bigr)\qquad(s\in\R)
\end{equation}
such that $e^{isT_0}$ is transitive for every real $s\ne0$.
\end{proposition}

\subsection{Two kinds of steps}
Let $(E,S)$ be a model, and let $D,W,\nu$ be as in Proposition~\ref{prop:lift} for some $K,\gamma,\delta,\varepsilon'$.

\emph{Test step.} $R=\{0\}$, $E'=E^D$, $S'=W$ and $N=0$.

\emph{Spectral step.} Let $Z\subset\Sigma$ be finite and nonempty, and let $0<\kappa\le\min(\nu,1-\max(\|W\|,\frac12))$. Let $R,V_R,N$ be as in Lemma~\ref{lem:normal} with $\|V_R-N\|\le\kappa/2$. The operator $W\oplus V_R$ on $E'=E^D\oplus R$ is nilpotent, and $\sg(W\oplus V_R)=\sg(W)$. It is a limit of cyclic nilpotent operators. So by Lemma~\ref{lem:semi} there is a cyclic nilpotent operator $S'$ on $E'$ with
\begin{equation}\label{eq:spec}
\|S'-W\oplus N\|<\kappa,\qquad\|S'\|<1,\qquad\sg(S')\le\sg(W)+\kappa .
\end{equation}

\begin{lemma}\label{lem:detect}
Let $E'=E^D$, $S'=W$ come from a test step, and let $c>0$. There is $\mu>0$ such that for all $x,y\in E'$ with $\|x\|,\|y\|\le1/c$, $\|L_-x\|\ge c$ and $\|L_+y\|\ge c$ there is $B\in\cW(E')$ with $\operatorname{Re}\ip{Bx}y\ge\mu$.
\end{lemma}
\begin{proof}
The set of these pairs $(x,y)$ is compact. For each of them $x_0\ne0$ and $y_{D-1}\ne0$. By Lemma~\ref{lem:chain} there is $q\in z^2\C[z]$ with $q(W)x=(0,\dots,0,y_{D-1})$, and $\ip{q(W)x}y=\|y_{D-1}\|^2>0$. A positive multiple $B$ of $q(W)$ belongs to $\cW(E')$. For $(x',y')$ near $(x,y)$ the number $\operatorname{Re}\ip{Bx'}{y'}$ is at least half of its value at $(x,y)$. By compactness finitely many operators $B$ suffice.
\end{proof}

\subsection{The recursion}
Let $\tau_k=1/(k+1)$ and $K_k=\{s\in\R:\tau_k\le|s|\le1/\tau_k\}$, and let $Z_k\subset\Sigma$ be finite sets such that every point of $\Sigma$ has distance at most $\tau_k$ from $Z_k$. We construct models $(E_k,S_k)$ and numbers $v_k,r_k>0$. The objects that belong to the passage from $E_k$ to $E_{k+1}$ get the index $k$; only the constant $C$ of Proposition~\ref{prop:lift} gets the index $k+1$, because it is used in the choice of $v_{k+1}$.

\emph{Start.} $E_0=\C^3$, $r_0=1$, and $S_0$ is a multiple of the shift, by a positive number so small that $\|S_0\|<1$ and $\sg(S_0)\le\varepsilon/2$; this is possible by Lemma~\ref{lem:semi}.

\emph{Choice of $v_k$.} When $S_k$ and, for $k\ge1$, the constant $C_k$ are known, choose $v_k>0$ with
\begin{equation}\label{eq:vk}
\begin{gathered}
v_k\le2^{-k-3}\min(\varepsilon,1),\qquad v_k\le v_{k-1}/2,\quad C_kv_k\le\tau_k\quad(k\ge1),\\
v_k\max\bigl(\tau_k^{-1},\|(S_k-\zeta)^{-1}\|\bigr)\le\tfrac12\quad\text{for all }\zeta\in\C\text{ with }\dist(\zeta,\Sigma)\ge\tau_k .
\end{gathered}
\end{equation}
This is possible, since $S_k$ is nilpotent and $0\in\Sigma$, so that $\|(S_k-\zeta)^{-1}\|$ is bounded on the set of these $\zeta$.

\emph{Step from $k$ to $k+1$.} Apply Proposition~\ref{prop:lift} to $(E_k,S_k)$ with $K=K_k$, $\gamma=v_k/4$, $\delta=r_k/2$ and $\varepsilon'=\tau_{k+1}$. This gives $D_k,W_k,\nu_k$ and a constant $C=:C_{k+1}$. If $k$ is even, make a test step, let $\mu_k$ be the number of Lemma~\ref{lem:detect} for $c=\tau_k$, and put $r_{k+1}=\min(r_k/2,\mu_k\tau_k/4)$. If $k$ is odd, make a spectral step with $Z=Z_k$ and $\kappa=\kappa_k\le v_k/4$, and put $r_{k+1}=r_k/2$. For $G\in\cB(E_k)$ let $\rho_k(G)=G^{\oplus D_k}\oplus0_{R_k}$ and $\tilde\rho_k(G)=G^{\oplus D_k}\oplus N_k$. Then
\begin{equation}\label{eq:step}
\|S_{k+1}-\tilde\rho_k(S_k)\|\le v_k/2,\qquad\sg(S_{k+1})\le\sg(S_k)+v_k/2,
\end{equation}
so $\sg(S_k)\le\varepsilon$ for all $k$, and for all $B_-,B_+\in\cW(E_k)$ and all $s\in K_k$ there is $F\in\cE_s$ with
\begin{equation}\label{eq:split}
\begin{gathered}
|F|_1\le C_{k+1},\qquad\sup_\Sigma|F|\le\tau_{k+1},\qquad F(S_{k+1})\in\cW(E_{k+1}),\\
\|F(S_{k+1})-\Delta_k(B_-,B_+)\|\le r_k/2\le r_k-r_{k+1}.
\end{gathered}
\end{equation}

\subsection{The limit}
We regard $E_k$ as a subspace of $E_{k+1}$ by means of the isometry $J_k$, and let $\HH$ be the completion of $\bigcup_kE_k$, a separable infinite-dimensional Hilbert space. The maps $L_{k,\pm}:E_{k+1}\to E_k$ are the identity on $E_k$. We have $\rho_k(G)J_k=J_kG=\tilde\rho_k(G)J_k$ for $G\in\cB(E_k)$. So the operators $\rho_{m-1}\cdots\rho_k(G)$ on $E_m$, $m\ge k$, define an operator $\hat G$ on $\HH$ with $\|\hat G\|=\|G\|$ and $\hat G|_{E_k}=G$, and the operators $\tilde\rho_{m-1}\cdots\tilde\rho_k(S_k)$ define an operator $\tilde S_k$ on $\HH$ with $\tilde S_k|_{E_k}=S_k$ and $\|\tilde S_k\|\le1$, since $\|N_j\|\le\frac12$. The restriction of $\tilde S_k$ to $E_m$ is, after a permutation of the summands, an orthogonal sum of copies of $S_k$ and of operators $N_j$, $k\le j<m$. Because $\tilde\rho_j(G)-\tilde\rho_j(G')=\rho_j(G-G')$, \eqref{eq:step} gives $\|\tilde S_{k+1}-\tilde S_k\|\le v_k/2$, and since $v_{j+1}\le v_j/2$, the limit
\begin{equation}\label{eq:T}
T_0=\lim_k\tilde S_k\quad\text{exists in norm, and}\quad\|T_0-\tilde S_k\|\le v_k,\quad\|T_0\|\le1 .
\end{equation}

\begin{lemma}\label{lem:cert}
Let $k\ge1$, and let $F$ be an entire function with $F(0)=0$, $|F|_1\le C_k$ and $\sup_\Sigma|F|\le\tau_k$. Then $\|\widehat{F(S_k)}-F(T_0)\|\le2\tau_k$.
\end{lemma}
\begin{proof}
By~\eqref{eq:price}, \eqref{eq:T} and~\eqref{eq:vk}, $\|F(\tilde S_k)-F(T_0)\|\le C_kv_k\le\tau_k$. Let $Y_m$ be the restriction of $F(\tilde S_k)-\widehat{F(S_k)}$ to $E_m$, $m\ge k$. Then $Y_k=0$ and $Y_{m+1}=Y_m^{\oplus D_m}\oplus F(N_m)$, and $\|F(N_m)\|\le\sup_\Sigma|F|$, as $N_m$ is self-adjoint with $\sigma(N_m)\subseteq\Sigma$. So $\|Y_m\|\le\tau_k$ for all $m$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:T}]
\emph{Spectrum.} Let $\zeta\notin\Sigma$ and choose $k$ with $\tau_k\le\dist(\zeta,\Sigma)$. For $m\ge k$ the restriction of $\tilde S_k-\zeta$ to $E_m$ is an orthogonal sum of copies of $S_k-\zeta$ and of operators $N_j-\zeta$, and the norms of the inverses are bounded by $\max(\tau_k^{-1},\|(S_k-\zeta)^{-1}\|)$. So $\tilde S_k-\zeta$ is invertible with this bound for its inverse, and $T_0-\zeta$ is invertible by~\eqref{eq:vk} and~\eqref{eq:T}. Now let $\zeta\in\Sigma$. For odd $k$ there are $\zeta_k\in Z_k$ with $|\zeta-\zeta_k|\le\tau_k$ and a unit vector $f_k\in R_k\subseteq E_{k+1}$ with $N_kf_k=\zeta_kf_k$. We have $\tilde S_kf_k=\tilde\rho_k(S_k)f_k=\zeta_kf_k$, and hence $\|(T_0-\zeta)f_k\|\le v_k+\tau_k\to0$. So $\zeta\in\sigma(T_0)$.

\emph{Growth.} Let $s\in\R$. For $m\ge k$ the restriction of $e^{is\tilde S_k}$ to $E_m$ is an orthogonal sum of copies of $e^{isS_k}$ and of unitary operators $e^{isN_j}$. So
\[
\|e^{is\tilde S_k}\|\le\max(\|e^{isS_k}\|,1)\le\exp\bigl(\theta(|s|)+\varepsilon\min(|s|,1)\bigr),
\]
and~\eqref{eq:growth} follows, since $e^{is\tilde S_k}\to e^{isT_0}$ as $k\to\infty$.

\emph{Transitivity.} Let $s\ne0$ be real. Suppose that $\cN$ is an invariant subspace of $e^{isT_0}$ and that there are $v\in\cN$ and $w\in\cN^\perp$ with $v\ne0$ and $w\ne0$. Let $\|(x,y)\|^2=\|x\|^2+\|y\|^2$. Let $c\in(0,1]$ with $4c\le\min(\|v\|,\|w\|)$. Choose an even $k$ so large that $s\in K_k$, $\tau_k\le c$ and $\max(\|(v,w)\|^2,\|v\|+2c,\|w\|+2c)\le1/\tau_k$, and that there are $v^\circ,w^\circ\in E_k$ with $\|v^\circ-v\|,\|w^\circ-w\|<c/4$. Then $s\in K_n$ for all $n\ge k$. Put $\mu=\mu_k$.

\emph{Step 1. For all $x,y\in E_{k+1}$ there is $B\in\cW(E_{k+1})$ with}
\[
\mu\le\operatorname{Re}\ip{Bx}y+\frac\mu{c^2}\,\|(x-v^\circ,y-w^\circ)\|^2.
\]
If $\|(x-v^\circ,y-w^\circ)\|\ge c$, take $B=0$. Otherwise $\|x\|\le\|v\|+2c\le1/\tau_k$ and $\|y\|\le1/\tau_k$. Since $L_{k,-}$ is the identity on $E_k$ and has norm at most $\sqrt2$, we have $L_{k,-}x-v=L_{k,-}(x-v^\circ)+(v^\circ-v)$ and $\|L_{k,-}x-v\|\le\sqrt2c+c/4<2c$, so $\|L_{k,-}x\|\ge2c\ge\tau_k$, and in the same way $\|L_{k,+}y\|\ge\tau_k$. So Lemma~\ref{lem:detect} applies.

\emph{Step 2. For all $n>k$ and $x,y\in E_n$ there is $B\in\cW(E_n)$ with}
\begin{equation}\label{eq:prop}
\mu\le\operatorname{Re}\ip{Bx}y+\frac\mu{c^2}\,\|(x-v^\circ,y-w^\circ)\|^2+(r_{k+1}-r_n)\,\|(x,y)\|^2,
\end{equation}
\emph{and for $n>k+1$ there is $F\in\cE_s$ with $\|\hat B-F(T_0)\|\le2\tau_n$.} For $n=k+1$ this is Step~1. Suppose it holds for $n$, and let $x,y\in E_{n+1}$. Apply it to $(L_{n,-}x,L_{n,-}y)$ and to $(L_{n,+}x,L_{n,+}y)$, and let $B_-,B_+\in\cW(E_n)$ be the operators obtained. Take the mean of the two inequalities. By~\eqref{eq:average} the first terms give $\operatorname{Re}\ip{\Delta_n(B_-,B_+)x}y$. By~\eqref{eq:energy} the mean of $\|(L_{n,\pm}x,L_{n,\pm}y)\|^2$ is at most $\|(x,y)\|^2$, where $r_{k+1}\ge r_n$, and since $L_{n,\pm}v^\circ=v^\circ$ and $L_{n,\pm}w^\circ=w^\circ$, the mean of $\|(L_{n,\pm}x-v^\circ,L_{n,\pm}y-w^\circ)\|^2$ is at most $\|(x-v^\circ,y-w^\circ)\|^2$. Let $B=F(S_{n+1})$ with $F$ from~\eqref{eq:split} for $B_-$, $B_+$ and $s$. Replacing $\Delta_n(B_-,B_+)$ by $B$ changes the first term by at most $(r_n-r_{n+1})\|x\|\|y\|\le(r_n-r_{n+1})\|(x,y)\|^2$. This gives~\eqref{eq:prop} for $n+1$, and the last claim follows from Lemma~\ref{lem:cert}.

\emph{Step 3.} Let $x_n,y_n\in E_n$ with $x_n\to v$, $y_n\to w$, and let $B_n$ and $F_n$ be as in Step~2 for $(x_n,y_n)$. The operator $F_n(T_0)$ is a polynomial in $e^{isT_0}$. So $F_n(T_0)v\in\cN$ and $\ip{F_n(T_0)v}w=0$. As $\|\hat B_n\|\le1$ and $\hat B_n|_{E_n}=B_n$,
\[
|\ip{B_nx_n}{y_n}|\le\|x_n-v\|\|y_n\|+\|v\|\|y_n-w\|+2\tau_n\|v\|\|w\|\longrightarrow0 .
\]
Passing to the limit in~\eqref{eq:prop} we get
\[
\mu\le\frac\mu{c^2}\,\|(v-v^\circ,w-w^\circ)\|^2+r_{k+1}\,\|(v,w)\|^2\le\frac\mu{c^2}\cdot\frac{2c^2}{16}+\frac{\mu\tau_k}4\cdot\frac1{\tau_k}<\mu ,
\]
a contradiction.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We have $\theta(1)>0$, since otherwise $\theta=0$, because $\theta$ is concave and nondecreasing. For the same reason
\begin{equation}\label{eq:half}
\theta(1)\min(s,1)\le\theta(s)\qquad(s\ge0).
\end{equation}
The function $s\mapsto\frac12\theta(s/2)$ is a regular growth function that satisfies~\eqref{eq:div}. Let $T_0$ be the operator of Proposition~\ref{prop:T} for this function and $\varepsilon=\theta(1)/4$, and let $T=2T_0$. Then $\sigma(T)=[-1,1]$, and $e^{isT}=e^{i(2s)T_0}$ is transitive for $s\ne0$. By~\eqref{eq:half} and $\min(2|s|,1)\le2\min(|s|,1)$
\[
\|e^{isT}\|\le\exp\bigl(\tfrac12\theta(|s|)+\tfrac14\theta(1)\min(2|s|,1)\bigr)\le e^{\theta(|s|)}\qquad(s\in\R).
\]
Every invariant subspace of $T$ is invariant under $e^{iT}$, so $T$ is transitive.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:powers}]
Multiplying $U$ by a number of modulus $1$, we may assume that $\Gamma=\{e^{it}:|t|\le\alpha\}$ with $0<\alpha\le\pi$. Let $T$ be the operator of Theorem~\ref{thm:main} for the regular growth function $s\mapsto\theta(s/\pi)$, and let $U=e^{i\alpha T}$. Then $\sigma(U)=\Gamma$, $\|U^n\|=\|e^{in\alpha T}\|\le e^{\theta(\alpha|n|/\pi)}\le e^{\theta(|n|)}$ for $n\in\Z$, and $U^n$ is transitive for $n\ne0$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:iff}]
Since $\theta(n)n^{-2}\le2\int_n^{n+1}\theta(s)s^{-2}\,ds$ for $n\ge1$, (i) implies that $\sum_{n\ge1}\theta(n)n^{-2}<\infty$. The bounds $\|U^n\|\le e^{\theta(|n|)}$, $n\in\Z$, imply $\|U^n\|\ge\|U^{-n}\|^{-1}\ge e^{-\theta(|n|)}$. So the series~\eqref{eq:wermer} converges absolutely, and (ii) follows from Theorem~\ref{thm:wermer}. Clearly (ii) implies (iii). If (i) does not hold, then (iii) does not hold by Corollary~\ref{cor:powers}.
\end{proof}

The condition on the integral is also necessary in Theorem~\ref{thm:main}: if the integral converges and $T$ is an operator with $\sigma(T)=[-1,1]$ and $\|e^{isT}\|\le e^{\theta(|s|)}$ for $s\in\R$, then the operators $e^{isT}$ with $s\ne0$, whose spectra have more than one point, are not transitive by Corollary~\ref{cor:iff}, applied to the function $s'\mapsto\theta(|s|s')$. For $0<|s|<\pi$ the operator $T$ is a norm limit of polynomials in $e^{isT}$, by Runge's theorem, so $T$ is not transitive either.

\begin{proof}[Proof of Corollary~\ref{cor:resolvent}]
Let $z=x+iy$ with $y>0$. Then $(z-T)^{-1}=-i\int_0^\infty e^{isz}e^{-isT}\,ds$, and hence
\[
\|(z-T)^{-1}\|\le\int_0^\infty e^{\theta(s)-ys}\,ds\le e^{L(y/2)}\int_0^\infty e^{-ys/2}\,ds=\frac2y\,e^{L(y/2)} .
\]
For $y<0$ one uses $(z-T)^{-1}=i\int_0^\infty e^{-isz}e^{isT}\,ds$.

Now let $c>0$. By Remark~\ref{rem:examples} there is a regular growth function $\theta$ with $\theta(s)=\frac c4s/\log s$ for large $s$; it satisfies~\eqref{eq:div}. There is $s_1$ such that $\theta(s)=\frac c4s/\log s$ and $\log s\ge c$ for $s\ge s_1$. Let $0<y\le1$. If $s\ge s_1$ and $\theta(s)>\frac12ys$, then $\log s<\frac c{2y}$ and $\theta(s)\le\frac14s<\frac14e^{c/(2y)}$. So $L(y/2)\le\theta(s_1)+\frac14e^{c/(2y)}$, and since $\log\frac2y\le C'+\frac14e^{c/(2y)}$ for a number $C'$, we get $\frac2ye^{L(y/2)}\le C\exp(\frac12e^{c/(2y)})\le C\exp\exp(c/y)$.
\end{proof}

\begin{remark}\label{rem:point}
Let $\theta:[0,\infty)\to[0,\infty)$ be nondecreasing with $\theta(1)>0$ and $\theta(s)/\log s\to\infty$ for $s\to\infty$. The construction also gives an invertible operator $U$ on $\ell^2$ with $\sigma(U)=\{1\}$ and $\|U^n\|\le e^{\theta(|n|)}$ for all $n\in\Z$ such that $U^n$ is transitive for every $n\ne0$. For this we replace $\Sigma$ by $\{0\}$ and all spectral steps by test steps. Then Lemma~\ref{lem:normal} is not needed, Lemma~\ref{lem:semi} uses only that $\theta(s)/\log s\to\infty$, and all other statements and proofs remain valid, except that the inclusion $\Sigma\subseteq\sigma(T_0)$ is now clear, since the spectrum of $T_0$ is not empty. For the function $\frac12\theta$ and $\varepsilon=\theta(1)/2$ we get an operator $T_0$ with $\sigma(T_0)=\{0\}$, and $U=e^{iT_0}$ has the required properties.
\end{remark}

\section{Remarks and questions}\label{sec:questions}

\subsection{Irregular bounds}
Corollary~\ref{cor:powers} applies to every function $\rho:\Z\to[1,\infty)$ with $\rho(n)\ge e^{\theta(|n|)}$ for some regular growth function $\theta$ that satisfies~\eqref{eq:div}. We do not know whether the regularity is necessary. In the result of Lyubich and Macaev on the separation of the spectrum it is not needed.

\begin{question}\label{q:irregular}
Let $\rho:\Z\to[1,\infty)$ satisfy $\rho(0)=1$, $\rho(m+n)\le\rho(m)\rho(n)$, $\rho(-n)=\rho(n)$ and $\rho(n)^{1/n}\to1$, and suppose that $\sum_{n\ge1}\log\rho(n)/n^2=\infty$. Is there a transitive operator $U$ on $\ell^2$ with $\sigma(U)=\T$ and $\|U^n\|\le\rho(n)$ for all $n\in\Z$?
\end{question}

Suppose that $\rho(n)$ is nondecreasing for $n\ge0$. Then $\log\rho(m)\le(1+\frac mn)\log\rho(n)$ for $m\ge0$ and $n\ge1$, so the least concave majorant of $\log\rho(n)$, $n\ge0$, is at most $2\log\rho(n)$ for $n\ge1$, and it vanishes at $0$, because $\log\rho(m)\le m\log\rho(1)$. Thus one half of it is a concave function $\theta$ with $\theta(0)=0$ and $\theta(n)\le\log\rho(n)$ that satisfies~\eqref{eq:div}, and only the convexity of $t\mapsto\theta(e^t)$ is a restriction.

This is a real restriction for our method. In the proof $U$ is a strong limit of operators $e^{iX}$ with nilpotent $X$ and $\|e^{inX}\|\le C\rho(n)$ for all $n\in\Z$. Let $t_0=1$ and $\theta(s)=s$ on $[0,1]$. If $\theta$ is defined on $[0,t_{k-1}]$, choose an integer $s_k>t_{k-1}$ with $\log s_k\ge\theta(t_{k-1})$, let $\theta$ have the slope $1/s_k$ on $[t_{k-1},t_k]$, and choose $t_k>s_k$ so large that $\int_{s_k}^{t_k}\theta(s)s^{-2}\,ds\ge1$. Then $\theta$ is concave and satisfies~\eqref{eq:div}, and $\rho(n)=e^{\theta(|n|)}$ satisfies the assumptions of Question~\ref{q:irregular}. But $\theta(s_k)\le1+\log s_k$ for all $k$. If $X$ is nilpotent and $\|e^{inX}\|\le C\rho(n)$ for all $n\ge1$, then $e^{inX}$ is a polynomial in $n$ whose degree is at most $1$. So $X^2=0$, and for every strong limit $U$ of such operators $(U-1)^2=0$. Hence, if the approximating operators act on finite-dimensional spaces, as in our construction, then for such functions their spectra must have more than one point.

\subsection{Different bounds in the two directions}\label{ss:asym}
By a theorem of Atzmon an invertible operator $U$ on a space of dimension at least $2$ is not transitive if $\|U^n\|=O(n^k)$ and $\|U^{-n}\|=O(e^{c\sqrt n})$ for $n\to\infty$ \cite[Theorem~1]{Atz80}, \cite[Theorem~4.2]{Atz84}; if $\sigma(U)=\{1\}$, a bound $e^{c\sqrt{|n|}}$ in both directions does not have this consequence. A contraction on a Hilbert space whose spectrum contains $\T$ is not transitive \cite{BCP88}, whatever the growth of the negative powers is. All other nonempty compact connected subsets of the closed unit disc, in particular the proper arcs of $\T$ and the set $\{1\}$, are spectra of transitive contractions on $\ell^2$ \cite{NK26}; for $\{1\}$ see also \cite{KL26a}. For the positive powers alone, no growth condition implies the existence of invariant subspaces, since there are transitive contractions. For closed invariant subsets in place of subspaces the limit is power boundedness: the closures of orbits show that every power bounded operator on a nonzero space has nontrivial closed invariant subsets, and for any prescribed bounds for $\|T^n\|$, $n\ge1$, that do not force $T$ to be power bounded, Badea \cite{Bad26b} constructed operators on $\ell^2$ without nontrivial closed invariant subsets that satisfy them.

If the spectrum of an invertible contraction $U$ is a proper arc of $\T$ with more than one point, then by Theorem~\ref{thm:wermer} $U$ is not transitive if $\sum_{n\ge1}\log\|U^{-n}\|/n^2<\infty$.

\begin{question}
Is this condition sharp? More precisely, let $\Gamma$ be a closed arc of $\T$ with more than one point, $\Gamma\ne\T$, and let $\theta$ be a regular growth function with $\int_1^\infty\theta(s)s^{-2}\,ds=\infty$. Is there a transitive contraction $U$ on $\ell^2$ with $\sigma(U)=\Gamma$ and $\|U^{-n}\|\le e^{\theta(n)}$ for all $n\ge1$?
\end{question}

\begin{question}
Let $\theta$ be a regular growth function with $\theta(s)/\sqrt s\to\infty$ for $s\to\infty$. Is there a transitive contraction $U$ on $\ell^2$ with $\sigma(U)=\{1\}$ and $\|U^{-n}\|\le e^{\theta(n)}$ for all $n\ge1$?
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}